\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.15in,top=1.18in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.06,0.31,0.37}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={A Counterexample to Mather's Differentiability Conjecture and Irrational Corners of Stable Norms},pdfauthor={Akram Younso (project director and contact)}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\ind}{\mathbf{1}}

\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\cF}{\mathcal F}
\newcommand{\cE}{\mathcal E}

\newcommand{\cW}{\mathcal W}

\newcommand{\Z}{\mathbb Z}

\newcommand{\co}{\operatorname{conv}}

\newcommand{\spn}{\operatorname{span}}

\newcommand{\nint}[1]{\lfloor #1\rceil}

\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries DYNAMICAL SYSTEMS \quad / \quad RIEMANNIAN GEOMETRY}
\hfill{\footnotesize\color{muted}31 December 2026}
\par\vspace{11pt}\noindent{\color{ink}\fontsize{22}{25}\selectfont\bfseries
A Counterexample to Mather's\\
Differentiability Conjecture and\\
Irrational Corners of Stable Norms\par}
\par\vspace{7pt}\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\vspace{3pt}
\noindent{\large\textbf{Akram Younso}}\quad{\small Project director and contact person}\\[2pt]
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}
\par\vspace{8pt}
\noindent\textbf{Abstract.}
We disprove the time-periodic differentiability conjecture of Mather as recorded by Massart.
Let $p\ge1$ be the dimension of the closure of $\Z v$ in the $d$-torus.
For $d\ge 2p+4$ we construct a smooth time-periodic Lagrangian, quadratic
and uniformly convex in velocity, whose average action has a vertex at
$v$. Its minimum is zero and $\beta(w)\ge c|w-v|$. Conversely, for $p>0$
a vertex requires $d>2p$. We also prescribe a whole polytope of minimizing
rotations, with a linear lower bound in the distance to the polytope.

For smooth Riemannian metrics on $\T^N$ we realize every centrally
symmetric polytope about the origin with interior whose vertex directions
each lie in a rational subspace of dimension at most $(N-3)/2$.
In particular the directions need not be rational. For every prescribed
nonzero direction in dimension $N\ge11$, including every completely
irrational one, a smooth metric can have a stable norm differentiable
there along a subspace of dimension exactly three, including the radial direction.
This answers the smoothness question of Burago, Ivanov and Kleiner.

The construction controls the winding of \emph{every} path by its total
action, with constants independent of duration. An integer recurrence
converts the desired rotation into a sequence of increasingly rare
corrections. Finite tests recover the relevant digits while the variables
being tested continue to move.

\section{Two differentiability questions}\label{sec:intro}

For a finite convex function $f$ on $\R^d$ write
\[
  D_f(v)=\{z:\text{the two-sided derivative of }s\mapsto f(v+sz)
                \text{ exists at }0\}.
\]
It is the annihilator of the differences of elements of $\partial f(v)$.
Thus $\dim D_f(v)=d-\dim\operatorname{aff}\partial f(v)$. We call $v$
a vertex if $D_f(v)=0$. For a norm at a nonzero vector the radial
derivative always exists, so we call a point on the unit sphere a
\emph{corner} if $D_f(v)=\R v$. Every vertex of a polyhedral norm ball
is a corner.

For $v\in\R^d$ and $0\ne h\in\R^N$ put
\[
 p(v)=\dim_{\mathbb Q}\spn_{\mathbb Q}\{1,v_1,\ldots,v_d\}-1,\qquad
 r(h)=\dim_{\mathbb Q}\spn_{\mathbb Q}\{h_1,\ldots,h_N\}.
\]
These are the dimensions of the closures of $\Z v$ and $\R h$ in
the respective tori. We call a direction rational if $r=1$ and
completely irrational if $r=N$ or $p=d$, as appropriate.

\smallhead{Time-periodic action}
For a smooth complete time-periodic Tonelli Lagrangian $L$ on $\T^d$,
with period one, write
\[
 \beta(v)=\min_{\mu}\left\{\int L\,d\mu:\int \dot x\,d\mu=v\right\},
\]
over invariant probabilities for the Euler--Lagrange flow with the time
circle included. We use the standard coordinates $\T^d=\R^d/\Z^d$.
Massart \cite[p.~3]{Massart} records Mather's conjecture
$\dim D_\beta(v)\ge p(v)$ for smooth time-periodic Lagrangians.
Massart proves $2p(v)\le d$ at a vertex and excludes equality on the
two-torus. Our examples give a negative answer to the conjecture
already for $p(v)=1$. Indeed, take $d=6$, $v=(\sqrt{2},0,\ldots,0)$ and
$P=\{v\}$ in Theorem~\ref{thm:periodic}. For $z\ne0$ the right slope at $v$
along $z$ is at least $c|z|$ and the left slope is at most $-c|z|$.
Thus $\dim D_\beta(v)=0<1=p(v)$.

\begin{thm}[Minimizing polytopes]\label{thm:periodic}
Let $p\ge1$ and $d\ge2p+4$. Let $P\subset\R^d$ be a nonempty compact
polytope, possibly a point, with $p(v)\le p$ for every vertex $v$.
There are $C^\infty$ functions $V,U$ on $\T^d\times\T$, with $V$
vector-valued and $U\ge0$, such that the Lagrangian
\[
                 L(x,\dot x,t)=\tfrac12|\dot x-V(x,t)|^2+U(x,t)
\]
has
\begin{equation}\label{eq:beta}
 \beta|_P=0,\qquad \beta(w)\ge c\,\dist(w,P)\quad(w\in\R^d)
\end{equation}
for some $c>0$. Every vertex supports a zero-action invariant measure
of that rotation. In the converse direction, for any smooth complete
time-periodic Tonelli Lagrangian, a vertex with $p(v)>0$ requires
$d\ge2p(v)+1$.
\end{thm}

\smallhead{Stable norms}
Let $g$ be a periodic smooth Riemannian metric on $\R^N$, identified
with a metric on $\T^N$. Its stable norm is
\[
             F_g(h)=\lim_{T\to\infty} T^{-1}d_g(0,Th).
\]
Burago, Ivanov and Kleiner \cite[p.~792]{BIK} proved
$\dim D_{F_g}(h)\ge 2$ at completely irrational directions.
They constructed examples of finite smoothness with nondifferentiability
at a prescribed direction from a full-measure set in sufficiently high
dimension. Their first question asks whether one can take $g$ smooth
of all orders. See also \cite[Section 7]{BCLQ}.
The following two theorems use $C^\infty$ metrics throughout.

\begin{thm}[An exposed face]\label{thm:face}
Under the hypotheses of Theorem~\ref{thm:periodic}, there is a
Riemannian metric on $\T^{d+1}$ with
\[
 F_g(v,1)=1\quad(v\in P),\qquad
 F_g(x,t)\ge t+c\,\dist(x,tP)\quad(t\ge0).
\]
Thus the unit ball has precisely $P\times\{1\}$ as its face exposed
by $dt$.
\end{thm}

\begin{thm}[The whole ball]\label{thm:ball}
Let $N\ge7$ and let $B\subset\R^N$ be a compact convex polytope with
$B=-B$ and nonempty interior. If every vertex $h$ satisfies
$2r(h)+3\le N$, then $B$ is the stable norm ball of a smooth Riemannian
metric on $\T^N$. Conversely, at any corner of any smooth Riemannian
stable norm on this torus with $r(h)>1$ one has $2r(h)\le N$.
\end{thm}

For rational vertex directions the realization theorem of Babenko
and Balacheff \cite{BB}, with a further construction by Jotz
\cite{Jotz}, applies already in dimension three and permits a prescribed
conformal class. Our construction allows higher rational ranks and
chooses the metric freely. The distinction between intermediate rank
and complete irrationality is important. For example, on $\T^8$
one can take the cross-polytope with opposite pairs
\[
     \pm(e_1+\sqrt2\,e_2),\quad \pm e_2,\ \ldots,\ \pm e_8 .
\]
This is consistent with the nonradial differentiability theorem
of \cite{BIK}, whose hypothesis is $r(h)=N$.

\section{Consequences in prescribed directions}\label{sec:geometry}

\begin{cor}\label{cor:directions}
Take $d\ge6$, $p=\lfloor(d-4)/2\rfloor$ and
\[
                 m=\left\lceil\frac{d+1}{p+1}\right\rceil .
\]
For every $v\in\R^d$ there is an $L$ as in
Theorem~\ref{thm:periodic} with $\dim D_\beta(v)=m-1$.
For every $0\ne h\in\R^{d+1}$ there is a smooth Riemannian metric
with $\dim D_{F_g}(h)=m$. In particular $m\le4$, with $m=3$ for
$d=8$ and all $d\ge10$.
\end{cor}

\begin{proof}
We first put $v$ in the relative interior of a simplex with $m$ vertices
each of irrationality at most $p$. Apply an invertible rational affine
change of coordinates taking the first $m-1$ entries of $v$ to strictly
positive numbers $\lambda_1,\ldots,\lambda_{m-1}$ of sum less than one.
For instance use a sufficiently small rational scaling followed by a
rational translation. Set $\lambda_m=1-\sum_{i<m}\lambda_i$.
Split the remaining $d-m+1\le mp$ coordinates into $m$ groups of
size at most $p$. For vertex $i$ use the $i$th unit vector in the
first $m-1$ coordinates if $i<m$, and zero there if $i=m$. In the
$i$th group use the transformed entries divided by $\lambda_i$, and
put zero in all other groups. The resulting vertices are affinely
independent, have the required irrationality and give the transformed
point with weights $\lambda_i$. Undo the rational change of coordinates.

On the simplex of Theorem~\ref{thm:periodic}, $\beta$ is constant.
At a relative interior point the lower bound in \eqref{eq:beta}
precludes a derivative in any direction outside the translation space
of its affine hull. Indeed the distance grows at least linearly with
a positive coefficient in both signs of such a direction.

For the norm, permute coordinates, reverse sign if necessary, and
rescale the chosen $h$ to $(v,1)$. The norm equals $t$ on the positive
cone over the simplex. At $(v,1)$ its two-sided derivatives exist on the
span of that cone. The distance term in Theorem~\ref{thm:face} dominates
the distance to this span, so gives the reverse inclusion. Permutations
are realized by pulling back the metric. Homogeneity and symmetry
remove the other normalizations.
\end{proof}

In dimension eight this uses a tetrahedron. Each of its four vertices
has just one free real coordinate after a rational change. Although a
completely irrational direction cannot itself be a corner, it can thus
belong to the relative interior of a three-dimensional face, with a
four-dimensional family of supporting functionals.

\smallhead{How the construction works}
The proof has two parts with different roles. Section~\ref{sec:lower}
proves the dimension obstructions by a quadratic oscillation estimate
on a set of minimizing orbits. The construction starts in
Section~\ref{sec:device}. Its central estimate is
\eqref{eq:wind}. It controls paths of arbitrary duration, including
those that depart from an exact orbit by a very small amount at each
of many steps. It gives Theorems~\ref{thm:periodic} and~\ref{thm:face}
in Section~\ref{sec:periodic}. Section~\ref{sec:norm} uses it a second
time to make simultaneous local bounds for every facet of a prescribed
ball. That step allows different vertices to use different time axes.
We first prove the constructions with one more dimension, using a
circle rotation. Section~\ref{sec:calendar} proves the stated bounds
by recording the clock in a finite alphabet.

One part of the argument, the nesting of finite tests along a rotation,
also occurs in the companion manuscript \cite{Companion}. There the
quantity being tested is fixed under the motion. Here winding continues
during the tests, including during a test inside another test.
Sections~\ref{sec:digits}--\ref{sec:estimate} show how to read a changing
quantity, undo the test, and control the error between consecutive
readings of a digit. We give all the details needed here.

\section{The dimension obstruction}\label{sec:lower}

We sharpen the dimension count of \cite[Theorems 3 and 5]{Massart}
at the borderline on tori. We include the arguments to make precise
which notion of irrationality enters each count.

\begin{lem}\label{lem:flat}
Let $E\subset\R^a$ be compact and suppose $f:E\to\R^b$ satisfies
$|f(x)-f(y)|\le C|x-y|^2$. If $a\le2b$ and $b>0$, then
$f(E)$ has zero $b$-dimensional Lebesgue measure.
\end{lem}
\begin{proof}
A cover by cubes of side $\delta$ gives the result if $a<2b$. At
equality the image of any null subset is null by the same estimate
with variable cube sizes. At a density point $x$ of $E$, every point of
$B(x,r)$ is within $o(r)$ of $E$, uniformly as $r\to0$, since otherwise
there would be a missing ball of comparable radius in $B(x,2r)$.
Divide a segment from $x$ to $y\in E\cap B(x,r)$ into $j$ equal parts
and replace the division points by nearest points of $E$. The oscillation
from $x$ to $y$ is at most $Cj(r/j+o(r))^2$. First let $r\to0$, then
$j\to\infty$. The image diameter on $E\cap B(x,r)$ is $o(r^2)$.
For fixed $\eta>0$, take a Vitali family of balls there with image
diameter at most $\eta r^2$. A disjoint subfamily covers the density
points up to a null set. The sum of the $b$-powers of the image
diameters is bounded by $C_E\eta^b$ since $2b=a$. Send $\eta$ to zero.
\end{proof}

\subsection{Periodic action}
Let $v$ be a vertex, choose $d+1$ affinely independent subgradients
$c_0,\ldots,c_d$, and put $a_i=c_i\cdot v-\beta(v)$. We use bounded Borel periodic functions $u_i$, spatially Lipschitz and dominated by
$L_i=L-c_i\cdot\dot x+a_i$. Thus along every arc with the time
variable advancing at unit speed,
\[
       u_i(x(b),b)-u_i(x(a),a)\le\int_a^b L_i\,dt .
\]
This is the usual critical domination property \cite{Bernard,Massart}.
Here is also a direct way to obtain the version we need. Each closed
arc of integral duration has nonnegative $L_i$-action. Otherwise a
minimizer among loops of that duration and starting phase gives a
periodic Euler--Lagrange orbit of negative average $L_i$, contrary to
the subgradient inequality. We use the classical Tonelli existence
and regularity theorem for the loop, with free base point. The endpoint
momenta agree by first variation. Closing an arbitrary arc with a
bounded-speed path of duration between one and two gives a lower
bound independent of duration for its action. Take the infimum of
$L_i$-actions over paths ending at the specified space-time point,
of arbitrary duration at least one, with free initial point and phase.
This gives bounded dominated functions by concatenation. For measurability it suffices to take piecewise smooth paths.
Translating any fixed such competitor in space and time gives a
continuous upper comparison with equality for that competitor, hence
the infimum is upper semicontinuous. To change the spatial endpoint,
replace the last unit by a minimizing segment between its endpoints.
These minimizers have uniformly bounded actions by comparison with
straight motion, hence bounded velocities somewhere by superlinearity
and everywhere by completeness and compactness over a unit interval.
Changing the last endpoint by $z$ with a linear variation costs
$O(|z|)$ uniformly. This gives the spatial Lipschitz estimate. This is the version used below.

Take a minimizing invariant probability at rotation $v$. The
domination inequalities over a unit of time are equalities almost
everywhere, since their nonnegative differences integrate to zero.
Choose an orbit with equality on every integer translate of this unit
interval simultaneously for all $i$. Denote its positions at the
sampling phase $\tau$ by $x_n$, $n\in\Z$. The velocities are uniformly
bounded by the preceding compactness argument, now using equality
and boundedness of the functions.

At each $x_n$ vary the endpoint of the incoming unit arc and the
start of the outgoing one by $z$ in a local chart. Taylor expansion
of their actions, domination, and the first variation formula give
\begin{equation}\label{eq:taylor}
 u_i(x_n+z,\tau)-u_i(x_n,\tau)
    = (L_{\dot x}(x_n,\dot x_n,\tau)-c_i)\cdot z+O(|z|^2)
\end{equation}
uniformly. The endpoint variations are linear in time on the unit
arcs, so the uniform remainder follows directly from the second
derivative bound on a compact set.

Write $C$ for the matrix of rows $c_i-c_0$, $1\le i\le d$.
On $\T^d$ form the map
\[
  G(x)=x+C^{-1}\big(u_i(x,\tau)-u_0(x,\tau)\big)_{i=1}^d\pmod{\Z^d}.
\]
It is quadratically continuous on the closure of the sampled positions
by \eqref{eq:taylor}. Subtracting calibration equalities gives
$G(x_n)=G(x_0)+nv$ on the torus. Choose $p(v)$ coordinates whose entries
of $v$ are rationally independent with $1$. Projection of this image
closure to the chosen coordinates is the entire $p(v)$-torus by the
torus rotation theorem. Lemma~\ref{lem:flat} in local charts therefore
forces $d>2p(v)$ when $p(v)>0$.

\subsection{The stable norm}
We recall two elementary facts about $F=F_g$. The distance from $x$
to $x+z$ differs from $d_g(0,z)$ by a uniformly bounded amount, by
translation by an integer vector. Almost subadditivity now gives the
defining limit, and uniform comparison with Euclidean length gives
a norm, with convergence uniform for $h$ in compact sets. For any
covector $a$ dominated by $F$, integer loops have length at least $a$
of their displacement, by repeating them. Thus there is a periodic
Lipschitz function $u_a$ with
\[
       a\cdot\Delta x+u_a(x_{\rm end})-u_a(x_{\rm start})
                         \le \operatorname{length}_g(x)
\]
for every path. Indeed take the infimum of length minus $a\cdot\Delta x$
from a fixed point with arbitrary lift of the endpoint. Closing by a
short arc bounds the infimum below, and short connecting arcs give
Lipschitz continuity.

Normalize $F(h)=1$ at a corner. Choose $N$ linearly independent
supporting covectors $a_i$, so $a_i\cdot h=1$. Let $A$ have these rows.
There is an entire unit-speed geodesic on which all the inequalities
are equalities on every subarc. For clarity, join $0$ to $Th$ by
minimizing geodesics of lengths $T+o(T)$. The sum of the $N$ defects
over each path is $o(T)$, with nonnegative additive defects on all
subarcs. For each integer $j$ take $T$ sufficiently large and split
into arcs of length $2j$ and a remainder. Some such arc has defect
less than $1/j$. A convergent subsequence of centered unit tangents
on the torus gives the asserted geodesic $\gamma$.

The map $G(x)=x+A^{-1}(u_{a_i}(x))_i$ modulo the lattice satisfies
$G(\gamma(t))=G(\gamma(0))+th$. First variation on the two adjacent
unit arcs as in \eqref{eq:taylor} gives, in local lifts,
\[
   G(x+z)-G(x)= h\,g_x(\dot\gamma,z)+O(|z|^2),
   \qquad x=\gamma(t).
\]
Here one varies length on regular unit-speed arcs, with the varied
speeds bounded away from zero. Let $K$ be the closure of the tangents
of $\gamma$ in the unit tangent bundle. Pass to limits for tangents
in $K$. At the same base point the limiting tangent is unique, by
the expansion and $h\ne0$. All these limiting geodesics remain
calibrated. The tangent depends continuously on the base in this set.

Project the target of $G$ to $r=r(h)$ coordinates with independent
entries of $h$. Its image on the base of $K$ covers $\T^r$.
Cover $K$ by finitely many local neighborhoods where the corresponding
geodesics cross a small fixed smooth transversal in the base, of
dimension $N-1$, in bounded small positive or negative time. This
uses continuous dependence and nonzero speed. Work on small closed
disks of these transversals, with compact sets of crossings, and
take local lifts of $G$. On projecting the $r$ coordinates further
perpendicularly to the projected $h$, the crossing maps have quadratic
oscillation by the expansion. If $N-1\le 2(r-1)$ and $r>1$,
Lemma~\ref{lem:flat} gives null images in $\R^{r-1}$. Sweeping them
along the projected $h$ gives a null subset of $\R^r$, even allowing
all integer translates. This contradicts coverage. Hence $N\ge2r$.

\section{An estimate for winding}\label{sec:device}

For an absolutely continuous path $\gamma=(x,t)$ on $\T^d\times\T$
write $\Delta x,\Delta t$ for the displacements of any lift.
Let $X=(V,1)$, fix a background Euclidean metric, and put
\[
  \cE(\gamma)=\int_0^T
          \left(|\dot\gamma-X(\gamma)|^2+U(\gamma)\right)\,ds .
\]
In this expression $s$ is the path parameter. The coordinate $t$ can
speed up, slow down or go backwards.

\begin{thm}[Winding estimate]\label{thm:wind}
Let $v_1,\ldots,v_M\in\R^d$ have $p(v_i)\le p$, $p\ge1$,
$d\ge2p+5$. Set $P=\co\{v_i\}$. There exist smooth $V,U$ as in
Theorem~\ref{thm:periodic} and a constant $C<\infty$ such that
\begin{equation}\label{eq:wind}
     \dist(\Delta x,(\Delta t) P)\le C(1+\cE(\gamma))
\end{equation}
on every path of every duration $T$. For each $v_i$ there is an
entire integral curve of $X$ on which $U=0$ and
$\Delta x=v_i T+O(1)$ on every interval of length $T$.

For a single $v$ one can confine the closure of the designated integral
curve to arbitrarily small neighborhoods of a finite union of smooth
arcs parametrized by $t\in[0,1]$. The union may be chosen before
specifying the size of the neighborhood, and translated on the torus.
\end{thm}

It is essential to use $\Delta t$ on the left. A slight uniform change
of speed along a zero-cost trajectory changes both displacements to
first order, at a cost of second order.

\smallhead{Reduction to binary outputs}
We work with one $v$ at a time, keeping a finite label that distinguishes
the components. The condition $p(v)\le p$ means
\[
             v=n_0/D+\sum_{i=1}^p B_i x_i,\qquad
             n_0,B_i\in\Z^d,\quad D\ge1,\quad x_i\in\R .
\]
This follows by taking a rational basis of the coordinates with $1$
and clearing denominators. Fix a large integer $A$, chosen independently
of these real numbers. Write
\[
    x_i=m_i+2A r_i,\qquad m_i=\lfloor x_i\rfloor-1,\qquad
               \frac1{2A}\le r_i\le\frac1A.
\]
At step $j$ the output is a vector $e(j)\in\{0,1\}^p$ and a residue
$\sigma(j)$ modulo $D$ which advances by one. Its spatial winding is
the integer vector
\begin{equation}\label{eq:output}
 n(j)=n_0\ind_{\{\sigma(j)=0\}}+
              \sum_{i=1}^p B_i(m_i+2A e_i(j)).
\end{equation}
We will find a uniform bound for the discrepancy between the counts
of $e_i$ and their targets $r_i$, with a term proportional to action
for inexact paths.

\smallhead{Choice of scales}
Use the constants
\begin{equation}\label{eq:params}
  q=2p+1,\quad b=10^6 A,\quad L=256,\quad D_0=100 A,\quad
  \epsilon=\frac1{10p},\quad \gamma_0=2+\epsilon,\quad
  \eta=\epsilon/4 .
\end{equation}
Choose $A$ sufficiently large, depending only on $p$. In particular
\begin{equation}\label{eq:balance}
            \rho=A^{-q/p},\qquad \rho b^{\gamma_0}<1 .
\end{equation}
Further lower bounds on $A$ are given below and are compatible with
this choice since $q/p=2+1/p$. All constants in estimates may depend
on the final choices. We write $C$ for finite positive constants
which may change between occurrences.

\smallhead{The variables}
We use $q$ coordinates $z$ for digits, one real variable $y$ for a
circle rotation, a single real auxiliary variable $w$ for testing one
coordinate at a time, and two more variables for a sequence of
letters. This accounts for $q+4=2p+5$ dimensions on a section.
The variables occupy ordinary bounded boxes in a chart. The
displacement in \eqref{eq:output} is realized by how the boxes move
between consecutive sections. The local values of $z,y,w$ are thus
independent of the choice of spatial winding.

\section{An integer recurrence for arbitrary rotations}\label{sec:digits}

\subsection{Weights and frequencies}
Fix one of the $p$ outputs, suppress its index, and set $s_0=r$.
Recursively choose
\begin{equation}\label{eq:recur}
 a_j=\lfloor 2/s_j-1/2\rfloor,\quad
 t_j=2/s_j-a_j,\quad c_j=\lceil A t_j\rceil,\quad
 s_{j+1}=t_j/c_j .
\end{equation}
Then $1/2\le t_j<3/2$, and $1/(2A)\le s_j\le1/A$ for all $j$
if $A\ge2$. The positive integers $a_j,c_j$ are at most $4A,2A$
respectively. Define
\[
  \lambda_0=1,\quad \lambda_{j+1}=s_j\lambda_j,\qquad
  \mu_0=r/2,\quad \mu_{j+1}=-t_j\mu_j/2 .
\]
Thus $\lambda_j\le A^{-j}$ and
$|\mu_j|\le(3/4)^j/(2A)$. The identities we will need are
\begin{align}
 2\lambda_j-a_j\lambda_{j+1}-c_j\lambda_{j+2}&=0,\label{eq:weight}\\
 -r+2\mu_0=0,\qquad 1+2\mu_1-a_0\mu_0&=0,\notag\\
 2\mu_{j+2}-a_{j+1}\mu_{j+1}-c_j\mu_j&=0.\label{eq:freq}
\end{align}
For the last identity use $a_{j+1}+t_{j+1}=2/s_{j+1}$ and
$t_j=c_j s_{j+1}$. The factor $2$ in \eqref{eq:recur} ensures that
the required frequencies decrease even when $2/s_j$ is extremely
close to an integer.

At a step let $f_j\in\{-1,0,1\}$ be finitely supported signed
corrections, chosen below. For an output $e\in\{0,1\}$ the changes
of the integer digits at levels $j\ge0$ are
\begin{equation}\label{eq:change}
     d_j=-e\ind_{\{j=0\}}+\ind_{\{j=1\}}
                   +2f_j-a_{j-1}f_{j-1}-c_{j-2}f_{j-2},
\end{equation}
omitting terms with negative indices. In particular $|d_j|\le10A$.
Two properties are immediate.
\begin{enumerate}
\item Every choice has $\sum_j\lambda_j d_j=r-e$, by
\eqref{eq:weight}. This identity will apply even to adversarial choices.
\item If, on every integer interval of length $m$, the count of $e$
differs from $mr$ by at most one, and each signed count of $f_j$
differs from $m\mu_j$ by at most three, then each sum of $d_j$ on
the interval has absolute value at most $D_0$. Indeed the terms
proportional to $m$ cancel by \eqref{eq:freq}.
\end{enumerate}

\subsection{Storing the digits}
Restore the output index $1\le i\le p$ in these definitions.
Arrange all positions $(i,j)$ in $q$ coordinates by writing
\begin{equation}\label{eq:layout}
         pj+i-1=qk+l,\qquad 0\le l<q,\quad k\ge0.
\end{equation}
Call $k$ the column and $l$ the coordinate. Denote the change
$d_{i,j}$ also by $d[k,l]$ in this ordering. One step acts by
\begin{equation}\label{eq:move}
             z_l'=z_l+ L\sum_{k\ge0}d[k,l]\,b^{-k-1} .
\end{equation}
For an exact orbit with bounded digit sums we can keep all $z_l$ in
\[
  K=\left\{ L\sum_{k\ge0} m_k b^{-k-1}:
             m_k\in\Z,\ |m_k|\le D_0\right\}
    \subset[-1/20,1/20].
\]
Indeed use the signed sums of each digit from a fixed origin of time.
The total allowance is $LD_0/(b-1)<1/20$. One correction $f_{i,j}$
changes three positions separated by $p$ in \eqref{eq:layout}.
It affects only its own column and possibly the next, since $2p<q$.
The two constant terms of \eqref{eq:change} are in column zero.

\subsection{Opportunities for corrections}\label{sec:pulses}
Let $\theta=y\bmod1$ turn by $\alpha=(\sqrt5-1)/2$ each step.
The update of $y$ is $y'=y+\alpha-e_*$, with $e_*\in\{0,1\}$.
For an exact orbit choose $e_*$ to keep $y\in[0,1)$. Write
$R\theta=\theta+\alpha$. We will use the estimates
\begin{equation}\label{eq:rotation}
 \|m\alpha\|_{\T}\ge1/(4m)\quad(m\ge1),\qquad
 \text{every arc of radius }\delta\text{ is hit within }C\delta^{-2}
 \text{ steps}.
\end{equation}
For the first, the product of $m\alpha-n$ and its algebraic conjugate
is a nonzero integer, and the conjugate is bounded by $4m$ for nearest
$n$. For the second, by pigeonholing with $Q=\lceil4/\delta\rceil$
choose $1\le m\le Q$ with $1/(4Q)\le\|m\alpha\|_\T\le1/Q$.
At most $4Q+1$ successive moves by this increment cover a turn with
gaps at most $1/Q$.

Column zero can use any signed corrections at every step. For each
$k\ge1$ put
\[
    \tau_k=1/(8k^{20}),\qquad \delta'_k=10^{-5}k^{-21}.
\]
The open arcs $I_k$ with centers $\tau_k$ and radii $\delta'_k$
have disjoint closures. Indeed $(k/(k+1))^{20}\le k/(k+1)$ gives
\[
  \tau_k-\tau_{k+1}\ge\frac{1}{8k^{20}(k+1)}
           \ge\frac{1}{16k^{21}}>\delta'_k+\delta'_{k+1}.
\]
Take a fixed smooth bump supported in $(-1,1)$,
equal to one on $[-1/2,1/2]$, with values in $[0,1]$. Translate and
rescale to obtain $\psi_k$ on $I_k$.

A letter offers two vectors in $\{-1,0,1\}^q$. One gives all
corrections in column zero. The other gives the corrections in
column $k$ multiplied by $\psi_k(\theta)$ for every $k\ge1$.
At most one of these columns acts at any step. Apply
\eqref{eq:change} and \eqref{eq:move} linearly to these data.
For each fixed letter the translation of $z$ is smooth in $\theta$.
Indeed the $k$th nonconstant term has derivatives of order $a$
bounded by $C_a b^{-k} k^{21a}$, a summable sequence.
If the second vector is nonzero, assign the letter the extra cost
\begin{equation}\label{eq:bumpprice}
             B(\theta)=\sum_{k\ge1} b^{-k}\psi_k(\theta)
                                                  (1-\psi_k(\theta)).
\end{equation}
Otherwise assign cost zero. This too is smooth. Replacing the multipliers
by $\ind_{\{\psi_k\ge1/2\}}$ changes the translation by at most a
constant times the assigned cost. We call this the integer update.

\begin{lem}\label{lem:exists}
At any initial phase one can choose two-sided letters with zero extra
cost, with the required bounded counts in part 2 above, and with
$z_l\in K$ for all times.
\end{lem}
\begin{proof}
Choose $e_i(n)=\lfloor(n+1)r_i\rfloor-\lfloor n r_i\rfloor$.
In column zero use the same floor differences with $\mu_{i,j}$
in place of $r_i$. For a position in column $k\ge1$, use the times
when $\theta$ is in the concentric half of $I_k$.
The gaps between them are at most $G_k=C k^{42}$ by
\eqref{eq:rotation}. We choose $A$ so large that
$G_k|\mu_{i,j}|\le1$ at every such position. This is possible
simultaneously since $j\ge\lfloor qk/p\rfloor$ and the bound on
$|\mu_{i,j}|$ decays geometrically in $j$, with prefactor $1/(2A)$.

At a visit $n$, with preceding visit $n'$, use the correction
$\lfloor n\mu_{i,j}\rfloor-\lfloor n'\mu_{i,j}\rfloor$. This
is $-1,0$ or $1$. Set the second vector to zero away from the visits.
The arcs are disjoint, so the choices are simultaneous. On an integer
interval the sum telescopes with each endpoint displaced by at most
$G_k$, and rounding contributes at most one. The error is at most
three. The bounded sums give the claimed $z_l$ by \eqref{eq:move}.
\end{proof}

\section{Tests at every resolution}\label{sec:schedule}

\subsection{The words}
Each letter, independently of its output and correction choices, specifies
one of finitely many operations on $w$. The basic word of order $n$ on
coordinate $l$ has the following $4n+4$ slots, in order.
\[
\begin{array}{cll}
\text{number}&\text{operation}&\text{type}\\[2pt]
 n+1 & w\mapsto w/b & C\\
 1 & w\mapsto w+z_l & A_l\\
 n & w\mapsto bw-Lm & D\\
 n & w\mapsto (w+Lm)/b & R'\\
 1 & w\mapsto w-z_l & S_l\\
 n+1 & w\mapsto bw & E
\end{array}
\]
A digit $m$ in a $D$ or $R'$ slot can be any integer in $[-D_0,D_0]$.
The type fixes the operation but leaves that digit free. There is also
an idle type $I$ leaving $w$ unchanged. Each operation uses the input
value of $z$ at its own step. All the other variables continue to update
at every slot.

Set
\[
  L_n=4n+4+\lfloor\eta n\rfloor,\qquad
  \delta_n=10^{-9}n^{-6},\qquad l(n)=n\bmod q .
\]
For a sufficiently large $n_0$ we schedule a test of coordinate $l(n)$
for every $n\ge n_0$. An order-$n$ test is the basic word with idle
slots and complete earlier tests inserted, having total length $L_n$.
An inserted test keeps its own coordinate and all its own insertions.

\begin{lem}[Scheduling]\label{lem:schedule}
There are open arcs $J_n$ of radius $\delta_n$ with the following
properties.
\begin{enumerate}
\item The $L_n$ translates $R^jJ_n$, $0\le j<L_n$, have disjoint
closures within each stage. They carry the types of an order-$n$
test. Prescriptions agree on all overlaps, and every new slot is
entirely in or entirely outside each older slot.
\item No order-$n$ slot meets any $I_k$ with $k\ge n-1$. Each inserted
test has this exclusion at its own order as well.
\item The complement of all slots has positive measure. Any orbit
visiting that complement unboundedly in both time directions breaks
into free times and complete finite maximal tests.
\item There is an increasing sequence $H_n=O(n^{12})$ such that
any $H_n$ successive rotation steps include a start in the concentric
quarter of $J_n$, the ensuing $L_n$ slots, and a further step.
\end{enumerate}
\end{lem}
\begin{proof}
Choose $n_0$ so large that $L_n\le5n$, $\lfloor\eta n\rfloor\ge\eta n/2$
and the sum $\sum_{n\ge n_0}2L_n\delta_n$ is less than $\eta/1000$.
Within a stage, disjointness follows from \eqref{eq:rotation}. Choose
the center at each stage using normalized length on the circle.
Exclude centers if either extreme slot center is in an old slot,
at cost at most $2\eta/1000$. The expected number of occupied centers
is at most $L_n\eta/1000$. Thus the set with more than
$\lfloor\eta n\rfloor$ occupied centers has measure at most $1/100$.

Exclude centers that put any slot center within $3\delta_n$ of any
old endpoint or within $4\delta_n$ of zero. The excluded lengths sum to
at most
\[
   12\delta_n L_n\sum_{n_0\le j<n} L_j+8\delta_n L_n=o(1).
\]
Increase $n_0$ if necessary. A center remains. Each new slot now has
constant membership in all older arcs, and its distance from zero
exceeds $2\delta_n$. The union of the $I_k$ for $k\ge n-1$ is within
$O(n^{-20})$ of zero. This proves the exclusion.

In orbit time an earlier test meeting this new block must lie entirely
inside it, as otherwise it covers an extreme slot. Inductively every
overlap of occurrences is nested. Thus the occupied slots are the union
of complete earlier tests. Copy their types and assign the basic word
in order to the first $4n+4$ vacant slots. Fill the remaining slots by
$I$. Each new slot has its own prescription, including those copied.
Any occupied time belongs to an occurrence, since slots are translates
of starting arcs. Between two free times the possible orders are bounded
by the length of the gap. This proves the decomposition. Finally apply
\eqref{eq:rotation} with $\delta_n/4$ and add $L_n+1$ steps.
\end{proof}

A slot inherited from an earlier test receives the full weight of
the new prescription. We will use this to avoid estimates involving
the distance to the boundary of an older slot.

\section{Reading a moving coordinate}\label{sec:exact}

The observation at the subtraction slot can be different from the one
at the addition slot. We need an identity which allows this difference.

\begin{lem}[Exact word]\label{lem:exact}
Consider one scheduled block with the indicated insertions. For every
constituent test of order $j$, including the outer one, suppose its
observed coordinate has increments in $b^{-j}\Z$ during that test.
\begin{enumerate}
\item For any digit choices for which $|w|\le5$ at every input and
output, every test restores its incoming $w$. For a test of order $j$
the coordinate at its addition slot lies within $6b^{-j}$ of $K$.
\item Conversely suppose all the observed coordinates are in $K$
at every step. For any $|w_{\rm in}|\le4$, one can choose digits
to restore the incoming value while keeping $|w|\le4$ throughout.
\end{enumerate}
\end{lem}
\begin{proof}
After deleting complete inner tests which restore $w$ and deleting
idle slots, call the two observations $z_A,z_S$. Their difference is
in $b^{-j}\Z$, including all changes during the insertions.
The $j$ reads followed by $j$ returns act by translation by an integer
multiple of $b^{-j}$. Hence
\[
  w_{\rm out}-w_{\rm in}
       =b^{j+1}\big(z_A-z_S+b^{-j}m\big)\in b\Z,\qquad m\in\Z .
\]
Boundedness forces equality to zero. At the end of the reads we have
\[
       b^j\left(z_A+b^{-j-1}w_{\rm in}
                      -L\sum_{k=0}^{j-1} m_k b^{-k-1}\right).
\]
Its magnitude is at most five. The displayed prefix, with zero tail,
belongs to $K$. This proves part 1 by induction from the innermost tests.

For the converse, after removing $j$ digits the two tails agree.
Indeed the difference of the tails, in units of $b^{-j}$, is an
integer of magnitude at most $2LD_0/(b-1)<1$. Use the first $j$ digits
of $z_A$ in the reads and the first $j$ digits of $z_S$ in reverse
order in the returns. At the end of the returns the value is
$z_S+b^{-j-1}w_{\rm in}$. In the middle the unperturbed tails or
reconstructed suffixes have size at most $1/20$, with an additional
error at most $4/b$. The contractions and final expansions keep
the bound four. Every deleted inner test can now be performed starting
with its specified incoming value, by induction. This works since the
evolution of $z$ is independent of $w$.
\end{proof}

Choose a phase returning to the free set in both time directions
unboundedly often, which is possible by recurrence and positive
measure. Take the orbit of Lemma~\ref{lem:exists}. During each test of
order $n$, the pulse exclusion in Lemma~\ref{lem:schedule} removes
corrections in columns $k\ge n-1$. The last affected column is
therefore at most $n-1$, so all changes are in $b^{-n}\Z$,
including inside inserted tests. Each inner test also has the
corresponding property at its own order. Take $w=0$ at the start
of each maximal test and use part 2. At free times use $I$.
This gives a two-sided schedule with all prescriptions respected,
all velocities of the clock realized by the stated choices of $e_*$,
and all signed counts as in Lemma~\ref{lem:exists}.

\smallhead{Why the returns have free digits}
During the reads one sees the prefix of the old value. During the
returns one must reconstruct the prefix of the new value. The tails
agree exactly, even though these two prefixes can differ. This is
why the construction does not require the motion to stop while it is
being checked.

\section{Errors on paths of arbitrary duration}\label{sec:estimate}

This section gives the discrete estimate used in
Theorem~\ref{thm:wind}. Fix a component. Consider a finite run of
letters with states at times $0,\ldots,m$ and prices $a_h\ge0$ at
steps $h=0,\ldots,m-1$. Use $|\cdot|_\infty$ in the boxes.
Fix a constant $C_*>0$ independent of the run and its length. We
impose the following conditions.
\begin{enumerate}
\item All $|w|\le9/2$, $|z|_\infty\le 3$, and each step of the
rotation on $\theta$, the integer update on $z$, and the actual
letter operation on $w$ has error at most $C_*\sqrt{a_h}$. The
integer update uses the rounded pulse at the actual phase, as after
\eqref{eq:bumpprice}. The residue in \eqref{eq:output} advances exactly.
\item A letter violating the prescribed type in the concentric
half of any order-$n$ slot has $C_* a_h\ge 2^{-n}$.
\item For a fixed finite $k_0$, specified below, all inputs obey
\begin{equation}\label{eq:coarse}
       \left\| b^{k+1} z_l/L\right\|_{\T}<1/4
       \qquad(0\le k<k_0,\ 0\le l<q).
\end{equation}
\end{enumerate}
The notation $a_h$ here denotes the price, separate from the
recurrence coefficients in \eqref{eq:recur}.

\begin{lem}[Detection at one time]\label{lem:read}
For every sufficiently large $n$, if $H_n$ successive steps have
total price at most $b^{-\gamma_0 n}$, then at some input in that
window,
\[
                 \dist(z_{l(n)},K)\le 7 b^{-n}.
\]
\end{lem}
\begin{proof}
Over the window the phase shadows the rotation from the first input
with error bounded by
\[
   \Delta_n=C_*\sqrt{H_n}\,b^{-\gamma_0 n/2}=o(b^{-n}).
\]
Use Lemma~\ref{lem:schedule} for this exact rotation. Each actual
phase over the selected test is in the concentric half of the new
slot, since $\Delta_n<\delta_n/4$. The price bound forces every type
in the test. The actual phases are also in the older arcs for all
inserted tests, by containment. Thus the exclusion of high columns
holds separately at every order used by the word.

Starting at the input of this test, replay exactly the integer
translations on $z$ recorded at the actual phases. They are fixed
vectors, so the error in $z$ stays at most $\Delta_n$. Replay the
prescribed affine operations on $w$ with these new observations
and the actual digit choices. Each step on the original $w$ has
additive error at most $C_*\sqrt{a_h}+\Delta_n$ relative to these
operations. On the outer basic word the cumulative exponent of $b$
in the linear part starts and ends at zero and stays between $-n-1$
and zero. Hence the product on any consecutive portion is at most
$b^{n+1}$. Insertions add at most $\lfloor\eta n\rfloor$ slots, each
with multiplier at most $b$. The replay error throughout is bounded by
\[
    2L_n b^{n+1+\lfloor\eta n\rfloor}\Delta_n=o(1)
\]
because $1+\eta<\gamma_0/2$. This includes the final output.
The replay stays within $|w|\le5$ and meets the lattice hypotheses
of Lemma~\ref{lem:exact}. Apply that lemma at the addition slot and
return to the actual observations.
\end{proof}

\subsection{Propagation between readings}
For a real $x$ let $\nint{x}=\lfloor x+1/2\rfloor$. Define integer
digits of every input, including those outside $K$, by
\begin{equation}\label{eq:digits}
  m[k,l](z)=\nint{b^{k+1}z_l/L}-b\nint{b^k z_l/L}.
\end{equation}
They are bounded by $(b+1)/2$. The nearest integer at scale zero,
$\nint{z_l/L}$, is always zero in the boxes.

\begin{lem}[Recovery of a step]\label{lem:recover}
One can fix $k_0$ independently of $C_*$. For all sufficiently
large $n$ depending on $C_*$, if the next $H_{n+q}$ steps from an
input have total price at most $b^{-\gamma_0(n+q)}$, then at that input
\begin{equation}\label{eq:exactchange}
       m[k,l](z')-m[k,l](z)=d[k,l]\qquad(0\le k<n,\ 0\le l<q),
\end{equation}
where $d$ is the integer digit change of that step.
\end{lem}
\begin{proof}
First suppose $k_0\le k<n$. Choose $j\in[k+1,k+q]$ with $l(j)=l$.
If Lemma~\ref{lem:read} applies at order $j$, the reading is within
$H_j$ steps. At that time the distance of $b^{k+1}z_l/L$ from an
integer is bounded by
\[
              D_0/(b-1)+(7/L)b^{k+1-j}<1/16 .
\]
When going from the input to the reading, contributions to this
rescaled coordinate from columns up to $k$ are integers. Contributions
from columns above $k$ can occur only at a pulse in some $I_u$
with $u\ge k$, since a correction reaches at most one column further.
All such arcs lie within $C k^{-20}$ of zero. In $H_{k+q}$ steps
distinct exact phases are separated by at least $1/(4H_{k+q})$.
Choose $k_0\ge2$ sufficiently large that $2C k^{-20}<1/(8H_{k+q})$
for all $k\ge k_0$. This choice is independent of the error constant.
For $n$ large, the phase perturbation over the full window is
$o(1/H_{n+q})$. There can therefore be at most one such pulse.
Its contribution above column $k$ is at most $10A/(b-1)$, while
the sum of rescaled translation errors is bounded by
\[
       b^n C_*\sqrt{H_{n+q}}\, b^{-\gamma_0(n+q)/2}/L=o(1).
\]
It follows that \eqref{eq:coarse} holds at this scale as well.

Here the use of Lemma~\ref{lem:read} can be made simultaneous for
all $k$ under consideration. Increase $k_0$ to at least $n_0$.
In the proof of that lemma at any $n_0\le j\le n+q$ the phase and
translation errors may be replaced by
$C_*\sqrt{H_{n+q}}\,b^{-\gamma_0(n+q)/2}$.
Even with the largest amplification
$2 L_{n+q} b^{n+q+1+\lfloor\eta(n+q)\rfloor}$ the resulting error
tends to zero. The same bound on total price also enforces every
required slot since $C_* b^{-\gamma_0(n+q)}<2^{-(n+q)}$.
Thus no dependence of $k_0$ on $C_*$ is needed.

For $k<k_0$ use the imposed condition \eqref{eq:coarse}. At each
scale $k<n$ round the step after multiplying by $b^{k+1}/L$. The
input is within $1/4$ of an integer and the noninteger remainder
of the change is at most $10A/(b-1)+o(1)<1/4$. Consequently
\[
  \nint{b^{k+1} z_l'/L}-\nint{b^{k+1} z_l/L}
       =\sum_{u=0}^k b^{k-u}d[u,l].
\]
Subtracting $b$ times the preceding scale proves \eqref{eq:exactchange}.
\end{proof}

\subsection{Summing the discrepancy}
For each output $i$ define a bounded function, with the indices
$(k,l)$ from \eqref{eq:layout},
\[
       \Phi_i(z)=\sum_{j\ge0}\lambda_{i,j}\,m[k,l](z).
\]
Its possible discontinuities cause no problem since we compare
values on actual consecutive states.

\begin{prop}[Uniform bound for a run]\label{prop:run}
Every run satisfying the three conditions at the beginning of the
section obeys
\begin{equation}\label{eq:run}
       \left|\sum_{h=0}^{m-1}n(h)-mv\right|
                     \le C\left(1+\sum_{h=0}^{m-1}a_h\right).
\end{equation}
\end{prop}
\begin{proof}
Write
\[
  E_h=\left|\Phi_i(z_{h+1})-\Phi_i(z_h)-r_i+e_i(h)\right|.
\]
It is bounded by a fixed constant. When the window in
Lemma~\ref{lem:recover} succeeds at order $n$, we have $E_h\le C\rho^n$.
Indeed all terms with $k<n$ agree with \eqref{eq:change}.
For the remaining terms $j\ge\lfloor nq/p\rfloor-1$, and the
weights have the geometric bound $A^{-j}$. Sum the tail for both
the decoded digits and the integer changes and use \eqref{eq:weight}.

For each $n$ sufficiently large, call a step bad at that order if the
window is incomplete or exceeds the price threshold. The number of
bad steps is bounded by
\[
       H_{n+q}\left(1+b^{\gamma_0(n+q)}
                                      \sum_{h=0}^{m-1}a_h\right).
\]
The first term counts the terminal part, and each price belongs to at
most $H_{n+q}$ windows of that length. For any step use its first bad
order from a fixed sufficiently large starting order onward. If the
preceding order is available, it succeeded. Otherwise use the fixed
bound on $E_h$. This gives
\[
 \sum_h E_h
 \le C\sum_{n\ge n_*}\rho^n H_{n+q}
             \left(1+b^{\gamma_0(n+q)}\sum_h a_h\right)
 \le C'\left(1+\sum_h a_h\right)
\]
by \eqref{eq:balance}. Telescope $\Phi_i$ and use \eqref{eq:output},
where the error in the count of residue zero is at most one.
\end{proof}

\section{Smooth realization and arbitrary paths}\label{sec:smooth}

We now realize the run estimate in a smooth flow. We give extension
details because arbitrary assigned windings and confinement to a
specified neighborhood will both be used for Theorem~\ref{thm:ball}.

\subsection{Section and transitions}
In a chart of $\T^d$ take coordinates $(y,z,w,u,v',\zeta)$ as described
in Section~\ref{sec:device}, with $\zeta$ the unused coordinates.
The chart is a scaled copy of an open Euclidean box large enough for
all the following bounded inputs and outputs. Its spatial diameter can
be made as small as desired. We call $v'$ a coordinate throughout
this subsection, distinct from the target rotation $v$.

Number the individual letters $\ell=1,\ldots,J$. A letter specifies
a component, the residue, all binary outputs and correction choices,
the clock wrap and the full operation on $w$ including any digit.
There are finitely many letters. Put
\[
  H=4J+4,\qquad d_\ell=3\ell,\qquad
  U_\ell=[d_\ell/H,(d_\ell+1)/H].
\]
The input strip of $\ell$ has $u\in U_\ell$, $v'\in[0,1]$.
Use the box bounds
\[
      |y|\le2,\qquad |z|_\infty\le2,\qquad
      |w|\le4,\qquad |\zeta|_\infty\le1 .
\]
On a neighborhood of each box the return map acts by
\begin{equation}\label{eq:return}
 \begin{split}
   y^+&=y+\alpha-e_*,\qquad z^+=z+F_\ell(y),\qquad
                     w^+=G_\ell(z,w),\\
   u^+&=Hu-d_\ell,\qquad (v')^+=(v'+d_\ell)/H,\qquad
                     \zeta^+=\zeta .
 \end{split}
\end{equation}
Here $F_\ell$ is the smooth translation using the actual bump values,
and $G_\ell$ is the operation in Section~\ref{sec:schedule}.
Relative to the same chart lift at source and target, the lifted
return also adds the integer vector \eqref{eq:output}.

\begin{lem}[Suspension]\label{lem:susp}
There is a smooth periodic time-dependent vector field $V$ with
these returns and these lifts. It is at rest in the spatial coordinates
on $0\le t\le1/4$. For each given positive width its trajectories
from the boxes can be kept within that width of a fixed finite
union of smooth arcs over $0\le t\le1$ in space-time.
\end{lem}
\begin{proof}
First omit $F_\ell$. The input boxes are disjoint by $u$, and their
affine images by $v'$. The linear maps have positive determinant.
Slightly enlarge the boxes preserving these properties. In the chart,
shrink them about their centers. Move the centers to distinct auxiliary
points and then to the target centers, one at a time, keeping all other
centers fixed during each move. Arrange the auxiliary points disjoint
from the starting and ending centers. Assign to the move for each letter
a loop with the required integer winding in the torus. All center
paths can avoid the other stationary centers. In dimension at least
two this follows by perturbing paths off finitely many points, without
changing their homotopy classes. Smooth each parametrization to be
constant near the ends of its allotted time.

At the target centers change the linear parts by paths in the group
of matrices of positive determinant at the small scale. All paths of
matrices are bounded and the finitely many center paths have positive
clearance during the moves. A sufficiently small shrink factor thus
gives disjoint moving boxes throughout. Expand to their disjoint
affine images. Extend the velocities of these embeddings to a global
time-dependent vector field by cutoffs on the enlarged moving boxes.
Take the cutoffs equal to one on neighborhoods of the original moving
boxes and zero near the boundaries of the enlargements.

Finally translate $z$ by the prescribed $F_\ell$, using the output
$y$ to recover its input value and disjoint cutoffs in the output
$v'$ strips. This shear is performed within the chart, using a
further cutoff equal to one on the compact set swept out there.
Run all steps in a compact subinterval of $(1/4,1)$. The lifts have
the stated windings because chart moves contribute no extra winding.

For the confinement assertion first fix a common spatial center and
the time intervals of the moves. For each letter take the curve at
this center except for its allotted winding, which follows any fixed
smooth representative of the required loop, constant near its ends.
These are the fixed arcs when paired with $t$. Shrink the chart about
the common center, choose the auxiliary points there, and perform
the obstacle-avoiding perturbations within any prescribed tolerance
of the chosen curves. Finally shrink the moving boxes as needed.
This proves the assertion also for closures of trajectories built
from consecutive returns. A space-time translation changes the origin
of the clock circle and preserves all displacements.
\end{proof}

\subsection{The cost of a violation}
In the box for $\ell$ let $B_\ell$ be the compact set obtained by
requiring the following two additional conditions.
\begin{enumerate}
\item $v'\in U_{\ell'}$ for a possible preceding letter $\ell'$,
meaning the same component and the preceding residue.
\item $\|b^{k+1}z_l/L\|_{\T}\le1/8$ for $0\le k<k_0$, $0\le l<q$.
\end{enumerate}
These finitely many coarse conditions hold for $z_l\in K$. A
nonnegative smooth function can be chosen with zero set exactly
$\bigcup_\ell B_\ell$. For example, cover its complement by countably
many positive bump regions with supports in the complement and make
the $j$th term have $C^j$ norm at most $2^{-j}$. Add the extra price
of \eqref{eq:bumpprice} for the indicated letters and the following
slot penalties, all localized by disjoint smooth cutoffs equal to
one near the respective $B_\ell$.

For each slot in each stage $n$ whose type differs from that of the
letter, add a smooth bump in $y\bmod1$ of height $2^{-n}$, positive
in the slot, constant at this height on the concentric half and zero
off the slot. Use a single rescaled smooth shape, so that the sum of
the $C^a$ norms at stage $n$ is at most
$C_a L_n 2^{-n}\delta_n^{-a}$, summable for every $a$.
Call the resulting function on the section $W$. Choose a smooth
$\chi\ge0$ supported in $(0,1/4)$ of positive integral, and set
\begin{equation}\label{eq:U}
                  U(x,t)=\chi(t)W(x),\qquad X=(V,1).
\end{equation}

For any bi-infinite legal letter sequence $\ell_h$, the strip
coordinates
\[
     u_h=\sum_{j\ge0}d_{\ell_{h+j}}H^{-j-1},\qquad
     v'_h=\sum_{j\ge1}d_{\ell_{h-j}}H^{-j}
\]
satisfy \eqref{eq:return} in their indicated intervals. Pair them
with the two-sided construction of Section~\ref{sec:exact}, the exact
residue progression and $\zeta=0$. All sampled states lie in the
sets $B_\ell$ and $W=0$. Thus $U=0$ along the entire trajectory.
Its displacement on complete steps is the sum of \eqref{eq:output}
up to bounded chart terms, by telescoping. The count bounds give
$\Delta x=vT+O(1)$ on every interval, allowing two partial steps.

\subsection{Sampling an inexact path}
\begin{proof}[Proof of Theorem~\ref{thm:wind}]
We first prove a bounded displacement error relative to a single
component for paths with $\cE$ below a fixed small threshold $a_0$.
On a subinterval of duration $s$ and price $a$ the lifted clock
increment differs from $s$ by at most $\sqrt{sa}$. For a sufficiently
long path take successive first hits of consecutive integer levels
of the lifted clock, starting with the first level at or above the
initial one. Stop when less than two units of duration remain. The
first and last partial pieces have durations at most two, and each
full step has duration $s_h\in[1/2,2]$ with $|s_h-1|\le\sqrt{2a_h}$,
where $a_h$ is its price. A piece of bounded duration has bounded
displacement by the velocity term in $\cE$.

Let $x_h$ be the section states at these hits and $F$ the return
map. Gronwall's inequality on a lifted full step gives distance at
most $C\sqrt{a_h}$ from the integral curve of $X$ from its start,
by Cauchy--Schwarz. This includes the effect of replacing $s_h$
by one at the end, and holds for lifts with the same initial point.
In particular
\begin{equation}\label{eq:sampling}
             \dist(x_{h+1},F x_h)\le C\sqrt{a_h},
                 \qquad W(x_h)\le C a_h .
\end{equation}
For the latter assertion $\sqrt U$ is Lipschitz. Indeed bounded
second derivatives and nonnegativity give $|\nabla U|^2\le C U$
by testing along the negative gradient direction. Apply the resulting
bound to $\sqrt{U+\delta}$ and let $\delta\downarrow0$. The exact
trajectory has $\sqrt U\ge c\sqrt{W(x_h)}$ on a fixed positive-length
interval of the initial quarter. Compare along the inexact trajectory
there and take $L^2$ norms to obtain \eqref{eq:sampling}.

By compactness, small enough $a_0$ puts every input in disjoint
neighborhoods of the $B_\ell$ where all the formulas hold and the
cutoffs equal one. Take the neighborhoods small enough to obtain
\eqref{eq:coarse}, $|z|_\infty\le3$ and $|w|\le9/2$.
In consecutive neighborhoods \eqref{eq:return} and
\eqref{eq:sampling} force compatible letters, since the finite
$v'$ strips are separated. More explicitly, on exact input boxes the
output $v'$ lies in $U_\ell$. Failure of compatibility for paths
of arbitrarily small price would, on passing to a limit of the two
inputs, place this same coordinate in a disjoint preceding strip.

Omit the last full step so that the last output used is also a sampled
input. Between these inputs the chart errors in \eqref{eq:return} are
$O(\sqrt{a_h})$. The assigned winding is the actual integer shift between
the input and output chart lifts by the lifted estimate and smallness
of $a_0$. To see this, the exact output from the first chart is in
a fixed compact subchart, possibly larger than the input boxes. The
scaled chart can be taken to have diameter less than $1/4$ on the
unit torus. An error sufficiently small cannot change which translate
contains the next input. Thus no per-step error has to be summed in
the lift. The extra cost \eqref{eq:bumpprice} allows the integer update
in place of the smooth one, with additional error $O(a_h)$ by
\eqref{eq:sampling}. The slot condition of Section~\ref{sec:estimate}
also follows from \eqref{eq:sampling}. Proposition~\ref{prop:run}
applies, with some finite $C_*$. The chart endpoints contribute a
bounded displacement, and $\Delta t$ on the retained steps equals
their number. Restoring the omitted pieces, we obtain
\[
                    |\Delta x-v_i\Delta t|\le C
\]
for a single component $i$. Short paths admit this bound with any
component.

Split an arbitrary finite-price path into at most $1+\cE/a_0$
pieces of price at most $a_0$. The sum $B$ of the negative parts of
their time displacements is at most $\cE/4$, since on a piece of
duration $s$ and price $a$ one has $\sqrt{sa}-s\le a/4$.
If $\Delta t\ge0$, use the convex combination given by the positive
time displacements, which sum to $\Delta t+B$. The difference
between the signed combination and $\Delta t$ times this convex
combination is at most $B\diam P$. If $\Delta t<0$ interchange
positive and negative parts, using the smaller total for the error.
Zero totals are immediate. Summing proves \eqref{eq:wind}, and
the existence and confinement statements were proved above.
\end{proof}

\section{Action and a prescribed face}\label{sec:periodic}

\begin{proof}[Construction for Theorem~\ref{thm:periodic} for $d\ge2p+5$]
Use $V,U$ from Theorem~\ref{thm:wind} for the vertices of $P$.
The Lagrangian of Theorem~\ref{thm:periodic} has identity velocity
Hessian. Its equations for the momentum $\pi=\dot x-V$ are
\[
       \dot x=\pi+V,\qquad
       \dot\pi=-(D_xV)^\top\pi+D_x U .
\]
They are complete by the linear growth bound. A zero-cost trajectory
is an Euler--Lagrange trajectory since $\pi=0$ and $D_xU=0$ there.
Time averages on each designated orbit have invariant probability
limits on the compact zero-cost graph, with rotation the given vertex.
Convex combinations prove $\beta|_P=0$.

For an invariant probability of finite action and rotation $w$,
apply \eqref{eq:wind} to its trajectories on $[0,T]$. Here $\Delta t=T$
and $\cE\le2\int_0^T L\,ds$. Integrating, using convexity of distance
to $TP$ and invariance, gives
\[
             T\dist(w,P)\le C\left(1+2T\int L\,d\mu\right).
\]
Divide by $T$ and let $T\to\infty$. This proves \eqref{eq:beta}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:face} for $d\ge2p+5$]
Use the same data and set
\[
      g((\xi,a),(\xi,a))=|\xi-aV|^2+(1+U)a^2.
\]
There is a constant $c>0$ such that
\[
  \tfrac12g((\xi,a),(\xi,a))-a+\tfrac12
   =\tfrac12\big(|\xi-aV|^2+(a-1)^2+Ua^2\big)
   \ge c\big(|\xi-V|^2+(a-1)^2+U\big).
\]
For the last term use $Ua^2\ge U/4$ if $|a|\ge1/2$ and boundedness
of $U$ otherwise. On paths parametrized by arc length this gives
\[
       \dist(\Delta x,(\Delta t)P)
               \le C\big(1+\operatorname{length}_g-\Delta t\big).
\]
Take minimizing paths of displacement $(Rx,Rt)$ and divide by $R$
as $R\to\infty$. This proves the lower bound. On the exact orbits
the speed is one and their displacement is $(Tv_i,T)+O(1)$ in
time $T$. Bounded endpoint errors and a change of initial point
have bounded cost by periodicity. Hence $F_g(v_i,1)\le1$ at every
vertex. Convexity completes the proof.
\end{proof}

\section{Prescribing every facet at once}\label{sec:norm}

We prove Theorem~\ref{thm:ball}. The issue is to impose all the
supporting inequalities of the prescribed polytope simultaneously
while attaining the exact cost at each vertex. The following lemma
converts the winding bound into a local estimate for closed forms.
All forms called constant below are constant in the standard flat
coordinates.

\begin{lem}[Local supporting forms]\label{lem:forms}
Take the data of Theorem~\ref{thm:wind} for one rotation $v$ and
let $K_*$ be the closure of its designated orbit in $\T^{d+1}$.
Let $\lambda>0$ and let $\cF$ be any finite family of constant
covectors satisfying
\[
                        |a(v,1)|\le\lambda \qquad(a\in\cF).
\]
There are a smooth Riemannian metric $g_*$ on a neighborhood of
$K_*$ and globally Lipschitz periodic functions $f_a$ with
\[
       |X|_{g_*}=\lambda\ \text{on }K_*,\qquad
       |a+df_a|_{g_*^*}\le1\quad\text{a.e.\ on that neighborhood}.
\]
\end{lem}
\begin{proof}
For each $a$ we may first change its sign to arrange
$0\le\theta_a=a(v,1)\le\lambda$. Set $\omega=a-\theta_a\,dt$.
Then $\omega(v,1)=0$, so the single-component winding estimate gives
\[
           \left|\int_\gamma\omega\right|\le C(1+\cE(\gamma))
\]
for all paths. Take the same $C>0$ for the finite family. Let $u$ be
the infimum of $C\cE(\gamma)-\int_\gamma\omega$ over all paths from
any starting point to the argument of $u$, with arbitrary duration.
It lies between $-C$ and zero. By concatenation it is Lipschitz,
using unit-speed short segments. Testing with every constant velocity
at points of differentiability and optimizing the quadratic gives
\begin{equation}\label{eq:dual}
        b(X)+(4C)^{-1}|b|^2\le C U,\qquad b=\omega+du
\end{equation}
almost everywhere. Norms on covectors in this proof without subscripts
are Euclidean.

Let $\varphi_s$ denote the flow of $X$. For a common positive time
$T$ to be chosen, set
\begin{align*}
 f_a(x)&=\frac1T\int_0^T
   \left(u(\varphi_s x)+\int_0^s\omega(X)(\varphi_r x)\,dr\right)ds,\\
 W_T(x)&=\frac1T\int_0^T U(\varphi_s x)\,ds .
\end{align*}
Here $x$ denotes the full space-time point. The form
$\xi=\omega+df_a$ is almost everywhere the average of
$\varphi_s^*b$ for $0\le s\le T$. This follows by the chain rule
and Fubini, or by writing the inner integral as the difference of
linear primitives on lifts. Since $D\varphi_s$ carries $X$ to $X$,
the average of \eqref{eq:dual} gives
\begin{equation}\label{eq:average}
        \xi(X)+c_T|\xi|^2\le C W_T
\end{equation}
with $c_T>0$ by Jensen's inequality and the uniform derivative bound
on this finite interval.

In addition $\xi(X)$ has the continuous representative
\[
  \frac1T\left(u(\varphi_T x)-u(x)+
                      \int_0^T\omega(X)(\varphi_s x)\,ds\right).
\]
Indeed differentiate the defining average along the flow. Its absolute
value on $K_*$ is at most $3C/T$ by the winding bound since $U$
vanishes on this invariant set. Choose $T$ large enough, then take
a neighborhood where $\xi(X)\ge-\lambda/4$ simultaneously for the
finite family. This averaging supplies the lower bound on the
longitudinal component needed for a reversible metric.

For a large common $M$ use
\[
   g_*=(\lambda^2+M W_T)
             \big(dt^2+M|dx-Vdt|^2\big),
\]
now with $x$ again spatial. On $K_*$ this has $|X|_{g_*}=\lambda$.
The squared dual norm of $a+df_a=\theta_a\,dt+\xi$ is
\[
  \frac{b_a^2+M^{-1}|\xi_x|^2}{\lambda^2+M W_T},
                  \qquad b_a=\theta_a+\xi(X).
\]
If $b_a\le\lambda/2$, then $|b_a|\le\lambda/2$ and it suffices to
use the uniform essential bound on $\xi$. Otherwise
\[
  \lambda^2-b_a^2
     \ge(\lambda+b_a)(c_T|\xi|^2-C W_T)
     \ge \lambda c_T|\xi|^2-C' W_T
\]
by \eqref{eq:average} and boundedness. Both cases give the claim for
large $M$. Finally undo any initial sign change, negating the
corresponding $f_a$.
\end{proof}

\begin{proof}[Construction for Theorem~\ref{thm:ball} in the range $N\ge8$, $N\ge 2r(h)+4$]
List one $h_i$ from each opposite vertex pair. For each pair choose
its sign and permute the coordinates so its last component is positive.
In these local choices write
\[
              h_i=(v_i,1)/\lambda_i,\qquad \lambda_i>0 .
\]
Then $p(v_i)=r(h_i)-1$. Apply Theorem~\ref{thm:wind} separately
to each $v_i$ in dimension $d=N-1$, using
$p=\max\{1,r(h_i)-1\}$. The assumed dimension inequality suffices.
All objects are transported back to the original coordinates.

We can make the orbit closures $K_i$ pairwise disjoint. First take
the finite families of reference arcs in Lemma~\ref{lem:susp}.
For any two families the set of translations causing intersection
is a finite union of images of two-dimensional rectangles under
smooth difference maps. It has measure zero in $\T^N$. Choose
translations successively and take disjoint neighborhoods of the
resulting compact families. Now realize each individual flow at
a sufficiently small width. This uses separate global fields for
the separate applications of Lemma~\ref{lem:forms}.

Let $\cF$ be the vertices of the polar $B^\circ$. Thus the gauge
of $B$ is $\max_{a\in\cF} a(\,\cdot\,)$, and
$|a(v_i,1)|\le\lambda_i$ in the coordinates for $h_i$.
Use Lemma~\ref{lem:forms} near each $K_i$. Choose disjoint open
neighborhoods inside the regions of its conclusion. For each $a$
combine the finitely many local functions by smooth cutoffs supported
in these neighborhoods, obtaining a Lipschitz $f_a$ which agrees
with the local function on a smaller neighborhood of every $K_i$.
A sufficiently large constant multiple of the Euclidean metric
dominates all $(a+df_a)^2$ almost everywhere. Blend this large
metric with each local metric by a smooth cutoff supported where the
local function still agrees, equal to one on a neighborhood of $K_i$.
The inequality of quadratic forms is convex in the metric, so
the resulting smooth $g$ satisfies
\[
                    g\ge (a+df_a)\otimes(a+df_a)
                         \quad\text{a.e. for every }a\in\cF .
\]
Consequently $a(\Delta x)+\Delta f_a\le\operatorname{length}_g$
on every path. To justify this even on the exceptional sets, convolve
the periodic $f_a$ with a smooth approximate identity. Uniform
continuity and ellipticity of $g$ bound the smoothed dual norms by
$1+o(1)$ everywhere. Integrate and pass to the limit.

Dividing along large displacements shows $F_g\ge\max_{a\in\cF}a$.
On the other hand, each designated orbit has length $\lambda_i T$
on an interval of duration $T$ and displacement
$T(v_i,1)+O(1)$ in its chosen coordinates. Thus $F_g(h_i)\le1$.
Symmetry and convexity prove that the entire ball is $B$.
\end{proof}

\section{Saving the clock coordinate}\label{sec:calendar}

We improve all three constructions by one dimension. The independent
circle rotation gave a particularly direct description of the
timing. It can be replaced by a clock recorded in the letters
themselves. The main point is to recover times modulo a polynomial
in $n$ from only $O((\log n)^2)$ consecutive symbols. That length is
short enough both for smoothness and for stability under errors.

\begin{thm}\label{thm:save}
The constructions of Theorems~\ref{thm:periodic}, \ref{thm:face} and
\ref{thm:wind} hold for $p\ge1$ and $d\ge 2p+4$.
The construction of Theorem~\ref{thm:ball} holds for $N\ge7$ and
$2r(h)+3\le N$ at every vertex.
\end{thm}

\subsection{A clock on a finite alphabet}
Use compatible residues modulo $2^j$ for all $j$, with addition
of one per step. These form the compact group of dyadic integers.
A residue modulo $2^j$ has measure $2^{-j}$ for the invariant
probability on this group. Only the finite residues enter the estimates.

\begin{lem}\label{lem:metadata}
There is a finite alphabet of extra symbols with the following
properties. For every initial dyadic time there is a bi-infinite
sequence of symbols from which the current time modulo $2^m$ can
be read starting at any position, using the next $C(1+m)^2$
symbols including that position. The decoding rules are defined
on all strings, and their outputs for the different moduli are
compatible even on arbitrary strings.
\end{lem}
\begin{proof}
Store the lowest 16 bits at every time. For each bit index $i\ge16$,
counting from zero, put $j_i=1+\lceil2\log_2(i+1)\rceil<i$.
Choose disjoint residue classes $b_i$ modulo $2^{j_i}$, successively.
This is possible since the moduli are nondecreasing and
$\sum_{i\ge16}2^{-j_i}<1$. One extra bit at each time stores bit
$i$ of that time if it belongs to class $b_i$, and zero if no
class applies.

If the current residue modulo $2^i$ is known, it determines the
first nonnegative offset $s<2^{j_i}$ to class $b_i$. Read the extra
bit there and subtract modulo two the carry produced by adding $s$
to the known $i$ bits. This gives bit $i$. The algorithm defines
compatible low bits on every string by its recursion. The largest
offset required is at most $4(m+1)^2$.
\end{proof}

\subsection{Residues for corrections and tests}
Keep \eqref{eq:params} and the integer recurrence. For
$k=2^j+s\ge1$, $0\le s<2^j$, put $h_j=20(j+1)$.
A pulse in column $k$ is allowed at times
\begin{equation}\label{eq:pulseres}
           t\equiv 2^{h_j}(1+2s)\pmod{2^{h_j+1+j}} .
\end{equation}
These classes are disjoint, by the valuation and then the next $j$
bits. Their periods are bounded by $C k^{21}$. Every time belonging
to a pulse of index at least $k$ is divisible by
$2^{20(\lfloor\log_2 k\rfloor+1)}\ge k^{20}$. Thus the union of
these pulses has at most one hit in every window of length less
than $k^{20}$. The allowed correction is the entire second vector
at a pulse, zero otherwise. The count construction in
Lemma~\ref{lem:exists} applies with these periodic opportunities.

Use test periods $P_n=2^{\lceil6\log_2 n\rceil}$, between $n^6$
and $2n^6$, starting at sufficiently large $n_0$. An order-$n$
test occupies $L_n$ successive residues modulo $P_n$.
Choose its starting residue uniformly when scheduling it.
The sum of occupied proportions is bounded by
$\sum_{n\ge n_0} L_n/P_n<\eta/1000$ for large $n_0$.
The same first-and-last exclusion and expected occupancy estimate
as in Lemma~\ref{lem:schedule} permit the indicated insertions.
Also exclude every start whose interval covers zero modulo $P_n$,
at cost $L_n/P_n$. Every pulse with index $k\ge n-1$ is zero
modulo $P_n$ by \eqref{eq:pulseres} for large $n$. Thus the required
exclusion holds. The periods divide all later periods, so overlaps
have the same nesting and the slots can inherit the earlier types.
A positive measure of times is free. Recurrence gives a two-sided
schedule as before. In particular the construction with exact
letters, including the independent clock symbols of
Lemma~\ref{lem:metadata}, works without $y$.

\subsection{Smooth functions of short blocks}
Number the enlarged finite alphabet again as in
Section~\ref{sec:smooth}. Retain $u,v'$ and their updates. If
$\cW=(\ell_0,\ldots,\ell_{R-1})$ is a word, its interval in $u$ is
\[
           \sum_{j=0}^{R-1} d_{\ell_j}H^{-j-1}+[0,H^{-R}].
\]
Intervals of length $H^{-R}$ have gaps at least $2H^{-R}$, by the
digit spacing and $H=4J+4$. A bounded scalar or vector function of
the word therefore has a smooth extension in the chart, constant on
the interval and its $H^{-R}/4$ neighborhood, obtained with disjoint
cutoffs in the $H^{-R}/2$ neighborhoods. For a function bounded by $B$
the order-$a$ derivative has bound $C_a B H^{aR}$, regardless of the
number of words. Nonnegative functions can keep their sign.

The contribution to \eqref{eq:move} from the second vector in column
$k\ge1$ is a function of $R_k=O((1+\log(k+1))^2)$ letters, by
\eqref{eq:pulseres} and Lemma~\ref{lem:metadata}. Extend it in this
way. The resulting series of translations in $z$ is smooth, since
\[
                  \sum_{k\ge1} b^{-k} H^{aR_k}<\infty
                      \qquad(a\ge0).
\]
In Lemma~\ref{lem:susp} the shear in $z$ now depends on the original
$u$. Recover it from the image $u^+$ by $(u^++d_\ell)/H$ on each
target strip distinguished by $v'$. The extension, windings and
localization are unchanged.

For $n\ge n_0$ choose nondecreasing integers $m_n=O(1+\log(n+1))$
so that $2^{m_n}$ is divisible by $P_n$ and by every pulse period for
$k\le4n$. Penalize either of the following failures by a single cost
$2^{-n}$ at that input.
\begin{enumerate}
\item The times decoded modulo $2^{m_n}$ at the input and at the
next step fail to differ by one in the forward direction.
\item The letter violates a prescribed order-$n$ type at the
decoded time modulo $P_n$.
\end{enumerate}
Extend these costs by the same rule, using the current word and
including the letters needed to decode from the next position.
Their sum is smooth, since the word lengths are again
$O((1+\log(n+1))^2)$. In the definition of $W$ replace both the
phase bumps and \eqref{eq:bumpprice} by these costs. Retain the
compact strip and coarse constraints, omitting $y$. Exact orbits
pay zero.

\subsection{Stability of the decoded clock}
We give details for imperfect paths. They matter because independent
decoding at adjacent times alone would supply no time ordering.
Use the sampled input estimates \eqref{eq:sampling}. For a block
of $R$ actual letters, iterating the inverse relation for $u$
puts its first input in the indicated word interval up to an error
\[
  \sum_{j=0}^{R-1} C_*\sqrt{a_{h+j}}\,H^{-j-1}.
\]
Here the final $u$ is in $[0,1]$ since all sampled states lie in
small neighborhoods of strips strictly inside $(0,1)$. Choose an
increasing bound $S_n=O((1+\log(n+1))^2)$ on all lengths needed
by the penalties through stage $n$ and pulses through $4n$. Use windows
\[
                H_n=P_n+L_n+S_n+3 .
\]
They can be taken increasing and are $O(n^6)$.

If such a window has total price at most $b^{-\gamma_0 n}$, the
above error is $O(b^{-\gamma_0 n/2})<H^{-S_n}/4$ for large $n$.
Except for the last $S_n+1$ slots, the extensions are therefore
evaluated on the plateaus for the actual words. The price bound
forces correct time increments modulo $2^{m_n}$ and all types
through stage $n$. By compatibility the same is true for every
smaller required modulus. An order-$n$ test is seen in full, and
its inserted tests have the exact exclusions at their respective
orders.

On this part of the window the contribution from columns $k\le4n$
is precisely the integer update. Ignore all higher columns in the
replay, adding error at most $C b^{-4n}$ per step. Thus in
Lemma~\ref{lem:read} replace $\Delta_n$ by
\[
    C\left(\sqrt{H_n}\,b^{-\gamma_0 n/2}+H_n b^{-4n}\right).
\]
The amplified bound still tends to zero. The same replacement at
order $n+q$ is uniform for all smaller orders in
Lemma~\ref{lem:recover}. All the required blocks fit before the
unused terminal slots of that larger window, since $P_j+L_j$ is
nondecreasing. To obtain the one-pulse bound in that proof, use
$H_{k+q}<k^{20}$ for large $k$ and divisibility in
\eqref{eq:pulseres}. Increase the fixed $k_0$ accordingly. Ignoring
the tail above $4(n+q)$ adds $o(1)$ even after multiplication by
$b^n$ and summing over the window. Thus the exact digit change holds
with the truncated correction at the step in question. Identity
\eqref{eq:weight} holds for any finite set of corrections, so the
same discrepancy bound and summation follow. More explicitly, on a
successful window at order $n+q$ use the corrections through column
$4(n+q)$, retaining their effects also in the next column. They obey
\eqref{eq:change} and agree with the decoded digit increments below
column $n$. The omitted contributions to the sum defining $\Phi_i$
are bounded by $C\rho^n$ uniformly in this truncation. Thus the
one-step error $E_h$ of Proposition~\ref{prop:run}, defined independently
of the truncation, is at most $C\rho^n$. No consistency between
truncations of different windows is needed. This proves
Theorem~\ref{thm:wind} without $y$, and the geometric arguments
give Theorem~\ref{thm:save}. \hfill$\square$

The dimension estimates leave three possible dimensions between
the obstruction and the construction. In the periodic problem the
unresolved range for a given $p>0$ is $2p+1$ through $2p+3$.
For a stable norm corner of rational rank $r>1$ it is $2r$ through
$2r+2$. A different question is whether at a prescribed completely
irrational direction one can reduce the three directions in
Corollary~\ref{cor:directions} to two.

\smallhead{Contributions}
OpenAI Codex agents developed the arguments and wrote the manuscript
under the direction of Akram Younso. The accompanying script checks
finite instances of the arithmetic and clock constructions.
\smallhead{Research support}
We welcome support for further research and formal verification,
particularly access to AI models and computing resources.
Please contact \href{mailto:AkramYounso@protonmail.com}{Akram Younso}.

\end{document}